\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Distortion rates for rank covers}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Distortion Rates and Two Thresholds for Rank Covers under Arbitrary Mixing},
  pdfkeywords={matroids, rate-distortion theory, fractional covers, exchangeability, multilinear representations}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}

\newtheorem{example}[theorem]{Example}
\newcommand{\E}{\mathbb E}

\newcommand{\cB}{\mathcal B}
\newcommand{\eps}{\varepsilon}
\newcommand{\ind}{\mathbf 1}

\newcommand{\cH}{\mathcal H}
\newcommand{\cL}{\mathcal L}
\newcommand{\cT}{\mathcal T}
\newcommand{\cP}{\mathcal P}
\newcommand{\KL}{\mathrm D}
\newcommand{\one}{\mathbf 1}
\newcommand{\sep}{\mathrm{sep}}
\newcommand{\R}{\mathbb R}

\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\Bin}{Bin}
\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\begin{document}
\title{Distortion Rates and Two Thresholds\\[2pt] for Rank Covers under Arbitrary Mixing}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
A rank cover approximates a matroid rank from above by a list of
matrices. One matrix must answer all $j$ queries in a test, with an
additive error of at most $tD$ per query on $t$ copies. We allow a
matrix to mix the copies arbitrarily. For each fixed order and budget
with at least one feasible length, we prove that a single distribution
on test columns, sampled independently across copies, bounds the
success probability of every matrix at every length by $e^{-tR}$,
where $R$ is the exact covering exponent along feasible lengths.
A mutual information formula holds even at a feasible boundary.
Over an infinite field the feasibility threshold is a local
optimization over subspace ranks in a closed cone. A second threshold,
given by expected excesses, determines when the rate vanishes
strictly above feasibility. For the non-Pappus matroid the mixed
thresholds are $0$ and $1/8$ at every fixed positive order.
With eight queries the worst total error is at most $420$ under
mixing and exactly $\lceil t/8\rceil$ without it. We compute the
full one-query rate and the exact separated fractional costs for
one through eight queries.

\end{abstract}


\section{Two questions about a list of matrices}

Fix a matroid and a field. A matrix of the correct total rank may
overestimate the rank of some subsets while giving the right answer on
others. By keeping several matrices we can choose one after seeing
the queries. If we have to answer several queries together, we must
use the same matrix for all of them. How much error must we allow
before every test can be answered? How much before a short list
suffices for all tests?

The gap can persist on arbitrarily many copies of a nine-element
matroid. For the non-Pappus matroid and eight simultaneous queries,
every positive allowance $D$ per copy eventually suffices for each
test. Yet for $0<D<1/8$ the minimum list size grows exponentially.
At $1/8$ a polynomial list suffices for all large lengths, and above
$1/8$ the size can be bounded independently of the number of copies.
A separate matrix on each copy cannot even achieve feasibility below $1/8$.

\subsection{Tests, witnesses and rates}

Let $M$ be a finite matroid with rank $f$ on $E$, where $n=|E|\ge1$
and $r=f(E)$. The field $K$ is infinite throughout the rank-cover
problem. Set $[t]=\{1,\ldots,t\}$ and use $F_t=f^{\oplus t}$ for the rank on $E\times[t]$, so
$F_t(U)=\sum_i f(U_i)$ for the sections $U_i$ of $U$.
A \emph{witness} is the column rank table $h$ of a matrix over $K$
with one column per element of $E\times[t]$ such that
\begin{equation}\label{eq:legal}
 h(U)\ge F_t(U)\quad\text{for all }U,\qquad h(E\times[t])=tr.
\end{equation}
A product of bases is the union of one chosen basis per copy.
We impose zero columns at target loops. Zeroing these columns can
only help, since all products of target bases must be independent.
Conversely, independence of those products and total rank $tr$ imply
\eqref{eq:legal} by basis extension. Matrices with the same rank
table count as one witness.

We consider two choices for $\cH_t$. The \emph{mixed} class allows all
such witnesses. In the \emph{separated} class the rank
table is a direct sum of $t$ one-copy witnesses. Both classes are
finite as sets of tables and are nonempty, since one may use generic
matrices on the nonloops of each copy. Only the separated class prescribes a direct
sum decomposition. In the mixed class even the span of one copy
can have dimension greater than $r$.

Fix an order $j\ge1$, independent of $t$. A letter
$a\in A=(2^E)^j$ lists $j$ subsets in one copy. A word
$x=(a_1,\ldots,a_t)\in A^t$ specifies queries
$U_\ell(x)=\bigcup_i(a_{i\ell}\times\{i\})$ for $1\le\ell\le j$.
Repetitions are allowed. For example, with $j=2$ each copy
contributes one subset to each of two queries. A single matrix
must serve both rows, with a separate budget for each. Define
\begin{equation}\label{eq:loss}
 L_h(x)_\ell=h(U_\ell(x))-F_t(U_\ell(x)),\qquad
 b_j(t)=\max_{x\in A^t}\min_{h\in\cH_t}\|L_h(x)\|_\infty .
\end{equation}
All excesses lie in $[0,nt]$. At distortion $D\ge0$ a witness covers
$x$ if $L_h(x)\le tD\one$ coordinatewise, where $\one$ is the vector of ones. Let $U_t(D)$ be the
minimum size of a list covering all words. Its fractional analogue
$U_t^*(D)$ minimizes $\sum_h w_h$ over $w_h\ge0$ such that
$\sum_{h:\,L_h(x)\le tD\one} w_h\ge1$ for every $x$. Both are infinite when $b_j(t)>tD$. Suppress $M,K,j$ and the
choice of class in the notation when clear. With natural logarithms set
\begin{equation}\label{eq:limits}
 d_j=\inf_{t\ge1}\frac{b_j(t)}t,\qquad
 S_D=\{t\ge1:b_j(t)\le tD\},\qquad
 R_j(D)=\lim_{\substack{t\to\infty\\ t\in S_D}}\frac{\log U_t(D)}t
\end{equation}
when $S_D$ is nonempty. We prove existence below. Use a superscript
$\sep$ when contrasting the separated class with the mixed one.

\subsection{Main results}

Write $\cP(B)$ for the probability simplex on a finite set $B$.
For $P\in\cP(A)$ the law $P^t=P^{\otimes t}$ samples columns
independently. The $j$ entries within each column may be dependent.
Our second threshold is
\begin{equation}\label{eq:tau}
 \tau_j=\max_{P\in\cP(A)}\inf_{k\ge1,\ h\in\cH_k}
             \frac1k\max_{1\le\ell\le j}\E_{P^k} L_h(X)_\ell .
\end{equation}
The maximum exists since the infimum of continuous functions is
upper semicontinuous. The same
witness is used for all the expectations. We write $\R_+=[0,\infty)$.

\begin{theorem}[Rate and thresholds]\label{thm:main}
In either class, $b_j(t)/t\to d_j\le\tau_j$.
The local formula for $d_j$ is given in Theorem~\ref{thm:local}.
If $S_D\ne\varnothing$, the limit in \eqref{eq:limits} exists, agrees
with its fractional analogue and equals
\begin{equation}\label{eq:prob}
 R_j(D)=\max_{P\in\cP(A)}\inf_{k\ge1,\ h\in\cH_k}
       -\frac1k\log P^k\{L_h\le kD\one\}.
\end{equation}
Use $-\log0=+\infty$. One maximizing $P_D$ satisfies, for every
$t\ge1$ and $h\in\cH_t$,
\begin{equation}\label{eq:strong}
 P_D^t\{L_h\le tD\one\}\le e^{-tR_j(D)} .
\end{equation}
The following bounds hold as $t$ tends to infinity.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Distortion & Size of a minimum cover\\
\midrule
$D<d_j$ & Infinite at every length\\
$d_j<D<\tau_j$ & $\exp(\Theta(t))$\\
$d_j<D=\tau_j$ & $\exp(o(t))$\\
$D>\tau_j$ & $O(1)$\\
\bottomrule
\end{tabular}
\end{center}
The table holds for both widths. At $D=d_j$ the set $S_D$ may be
empty or omit infinitely many lengths. For $S_D\ne\varnothing$
the rate also has the mutual information formula \eqref{eq:info}.
If $D>d_j$, then
\begin{equation}\label{eq:pressure}
 R_j(D)=\max_{\substack{P\in\cP(A)\\ \theta\in\R_+^j}}
 \left\{\inf_{k\ge1,\ h\in\cH_k}
 -\frac1k\log\E_{P^k} e^{-\langle\theta,L_h\rangle}
                  -D\|\theta\|_1\right\}.
\end{equation}
It suffices to use $\|\theta\|_1\le\log|A|/(D-d_j)$.
\end{theorem}

The strong converse in \eqref{eq:strong} has no prefactor. Any list
of at most $\exp(t(R_j(D)-\eps))$ matrices covers probability at most
$e^{-t\eps}$ under this same law, by a union bound. The law may depend
on the order, distortion and class. The block length in
\eqref{eq:prob} and \eqref{eq:pressure} is still unbounded.

The thresholds are infima. In particular $d_j$ is the infimum
of budgets giving eventual feasibility, and $\tau_j$ is the infimum
giving eventual feasibility with log list size $o(t)$. Neither
definition requires feasibility at the infimum.

\subsection{Relation to earlier work}

The exact rank interpolation problem and its covering width are
developed in \cite{li}. Here the test budget is shared across copies
within each row. Classical fractional covers multiply under hypergraph
products \cite[Theorems 1.6.1--1.6.2]{su}, and integral covers admit
logarithmic rounding bounds \cite{lovasz}. In our setting the family of
allowed covering sets can increase at each length. Even for separated
matrices, unused budget on one block can pay for excess on another.
Theorem~\ref{thm:product} needs only containment of each product in an
allowed set in addition to symmetry and feasibility at some length.
Its proof uses finite exchangeability \cite{df}. For comparison,
de Finetti bounds such as \cite{lw} dominate a symmetric law by a
mixture of product laws up to a polynomial factor. Here we seek one
product law giving an upper bound on every allowed payoff, with
no factor, after optimizing the exponential rate.

Type covering and mutual information are classical tools for
rate-distortion problems \cite{cs}. We use a relative entropy
argument for a fixed input law that also allows a new set of
reproduction matrices at every block length. For feasibility, the
closed cone of linear ranks links the problem to almost multilinear
representations \cite{ky}. Multilinear representations of non-Pappus
are known \cite{el,pz}. The key estimate for its covering rate will
concern nine individual vectors in an arbitrary quotient space.
Section~\ref{sec:pap} proves it directly. Our two thresholds compare
individual feasibility with subexponential list size. The bounded-list
statement is included to describe the strict upper regime at the
fixed resolution of one vector per element. We make no claim of
novelty for the rounding, concentration or type estimates.

\section{One distribution at all lengths}\label{sec:product}

We first prove the probability formula without using rank inequalities.
Let $A$ be any nonempty finite alphabet. At each length $t\ge1$ let
$\cB_t$ be a nonempty compact set of functions $A^t\to[0,1]$,
invariant as a family under permutations of the positions. Assume
\begin{equation}\label{eq:domprod}
 b\in\cB_s,\ c\in\cB_t\quad\Longrightarrow\quad
 \exists\,d\in\cB_{s+t}\quad d(x,y)\ge b(x)c(y)\quad\text{for all }x,y .
\end{equation}
Set $v_0=1$ and $v_t=\min_{\pi\in\cP(A^t)}\max_{b\in\cB_t}\E_\pi b$.
By minimax, $v_t$ is the greatest constant bounded above pointwise
by a convex combination of the payoffs. Indeed, the convex hull is
compact in finite dimension, and a minimizing law against a fixed
function can choose its smallest coordinate.

\begin{theorem}[Product law]\label{thm:product}
Suppose $S=\{t\ge1:v_t>0\}$ is nonempty. Then
\begin{equation}\label{eq:product}
 v:=\lim_{\substack{t\to\infty\\t\in S}}v_t^{1/t}
 =\sup_{t\ge1}v_t^{1/t}
 =\min_{P\in\cP(A)}\sup_{k\ge1,\ b\in\cB_k}
                  (\E_{P^k}b)^{1/k}.
\end{equation}
In particular the minimizing law controls every length, including
lengths outside $S$.
\end{theorem}
\begin{proof}
Combining optimal convex combinations in \eqref{eq:domprod} gives
$v_{s+t}\ge v_sv_t$. For any $m\in S$, choose a representative in
$S$ for each residue modulo $m$ attained by $S$. Every large $t\in S$
equals one such representative plus a nonnegative multiple of $m$.
Consequently $\liminf_{t\in S,\ t\to\infty}v_t^{1/t}\ge v_m^{1/m}$.
Taking the supremum gives the first equality. Any product law gives
at least $v$ on the right of \eqref{eq:product}. If $v=1$ we are done.

Fix $v<a<1$ and $m\in S$. Among multiples $t$ of $m$, starting at
zero, take successive record minima of $v_t/a^t$. There are arbitrarily
large records since this positive sequence tends to zero. At a record
choose an optimal input law $\pi_t$ and average over permutations.
Optimality is preserved. For each positive multiple $l\le t$ of $m$,
multiply a payoff $b\in\cB_l$ by an optimal mixture on the suffix,
using the constant one on the empty suffix when $l=t$.
By \eqref{eq:domprod} each product is dominated by an allowed payoff.
Hence
\begin{equation}\label{eq:prefix}
 v_{t-l}\E_{\pi_t} b(X_1,\ldots,X_l)\le v_t,\qquad
 \E_{\pi_t} b(X_1,\ldots,X_l)\le a^l .
\end{equation}

Let $\nu_t$ be the distribution of the empirical law of a word drawn
from $\pi_t$. Along a subsequence of records it converges weakly
to a probability measure $\nu$ on the compact simplex. Fix any
$k\ge1$, $b\in\cB_k$, and a positive multiple $u$ of $m$. The product
of $u$ copies of $b$ is dominated by a payoff at length $ku$.
Conditional on the empirical law, the first $ku$ positions are sampled
without replacement. Couple them to draws with replacement until a
position repeats \cite{df}. For $t\ge ku$, \eqref{eq:prefix} gives
\[
 \int (\E_{P^k}b)^u\,d\nu_t(P)
       \le a^{ku}+\binom{ku}{2}/t .
\]
First send $t$ to infinity along the subsequence. Then take $u$th
roots and let $u$ tend to infinity through multiples of $m$.
Continuity gives $\E_{P^k}b\le a^k$ at \emph{every} point of
$\supp\nu$, since any strict violation there persists on a set of
positive measure. The support was chosen independently of $k,b$.
Choose one point and pass to a convergent subsequence of such choices
as $a\downarrow v$. Every required inequality is closed.
\end{proof}

\begin{proof}[Proof of \eqref{eq:prob} and \eqref{eq:strong}]
Use $b_h=\ind_{\{L_h\le tD\one\}}$. Concatenating witnesses adds
their excess vectors, giving \eqref{eq:domprod} even if the joint
test can spend more than its proportional budget on one piece.
Permutations of copies preserve the witness class. Normalizing a
fractional cover to a probability measure and conversely scaling an
optimal mixture give $v_t=1/U_t^*(D)$, with $1/\infty=0$.
Thus $S=S_D$. At a feasible length,
\begin{equation}\label{eq:round}
 U_t^*(D)\le U_t(D)\le(2+t\log|A|)U_t^*(D).
\end{equation}
Indeed, sample $\lceil(1+t\log|A|)U_t^*(D)\rceil$ times independently
from the normalized cover. The expected number of missed words is at
most $e^{-1}$. Taking logarithms in Theorem~\ref{thm:product} gives
both claims and equality of the two limiting rates.
\end{proof}

The assumption $S\ne\varnothing$ cannot simply be dropped. On a
binary alphabet let the sole payoff at each length indicate that the
number of ones is even. This satisfies \eqref{eq:domprod}, but
$v_t=0$ at every positive length. Every product law gives probability
at least $1/2$ to even parity at length two. In particular no such
law has zero expectation for all payoffs.

\begin{example}[The one-letter game can give the wrong rate]
On a binary word, partition the positions into singletons and pairs.
A payoff is the indicator of prescribed bits on the singletons and
prescribed parities on the pairs. Under independent fair bits every
payoff has mean at most $2^{-\lceil t/2\rceil}$. A partition with as
many pairs as possible gives a matching cover by varying the
prescriptions. The exponent is $(\log 2)/2$, although at length one
it is $\log 2$. This example concerns the abstract game.
\end{example}

\section{The cost of making every test feasible}\label{sec:local}

A subspace rank over $K$ is $p(X)=\dim\sum_{e\in X}V_e$ for
subspaces in a common finite-dimensional space. Let $\cL_K$ be the
closed conic hull of these tables on $E$ and set
\begin{align*}
 B_{\rm mix}&=\{g\in\cL_K:g\ge f,\ g(E)=r,\ g(\{e\})=f(\{e\})
                                      \text{ for every }e\in E\},\\
 B_{\sep}&=\conv\cH_1,\qquad
 \delta_j(B)=\max_{a\in A}\min_{g\in B}
                   \max_{\ell\le j}\big(g(a_\ell)-f(a_\ell)\big).
\end{align*}
Both sets are compact and convex. In the first one, monotonicity and
the total rank bound all coordinates. We have $B_{\sep}\subseteq B_{\rm mix}$.

\begin{theorem}[Local formula for feasibility]\label{thm:local}
In either class, with the corresponding set $B$,
\[
             \lim_{t\to\infty} b_j(t)/t=d_j=\delta_j(B).
\]
In the mixed class, $d_{2^n}=0$ exactly when $f\in\cL_K$.
In the separated class this is equivalent to scalar representability.
\end{theorem}

The main point is to turn a subspace rank on one copy into a scalar
witness that dominates on \emph{all} subsets of a power. A test need
not contain all the copies of any label.

\begin{lemma}[Expansion on repeated columns]\label{lem:expand}
For $g\in B_{\rm mix}$ and $\eps>0$, some mixed witness $h$ of length
$k$ satisfies
\[
              f(X)\le h(X\times[k])/k\le g(X)+\eps\quad(X\subseteq E).
\]
If $kg$ itself is a subspace rank for a specified positive integer
$k$, one may take this $k$ and $\eps=0$.
\end{lemma}
\begin{proof}
Approximate $g$ uniformly within $0<\eta<\eps/2$ by a rational
nonnegative sum of subspace ranks. Clearing denominators and taking
direct sums gives $p_0/k$ for a subspace rank $p_0$. Set loop spaces
to zero and work on nonloops, since $g$ and $f$ ignore loops. Put
$a=\max_X(kf(X)-p_0(X))$, so $0\le a\le k\eta$.
Adjoin the same new $a$-dimensional summand to each nonloop space.
The resulting rank $p$ satisfies $kf\le p\le k(g+2\eta)$ pointwise.
In the exact case simply start with $p=kg$.

Assign one variable vector to each slot $(e,i)$ in the space for
$e$, and a variable common linear map to $K^{kr}$. Consider a product
of $k$ target bases. Any collection of its slots with label set $X$
has size at most $kf(X)\le p(X)$. Thus the slots of the product
admit independent representatives by the linear form of Rado's
theorem \cite{rado}. Here a subcollection is tight if the sum of
its spaces has dimension equal to the number of slots. To see the
selection argument, split off any nonempty proper tight
subcollection, choose its representatives by induction, and apply
induction in the quotient by their span. The dimension condition
there follows by adjoining the tight subcollection. If no such
subcollection exists, choose any nonzero vector for the first slot
and pass to its quotient, using the unit slack for all remaining
nonempty subcollections. The one-slot case is immediate.

For that product one can map the representatives to a basis of
$K^{kr}$. Its determinant is therefore a nonzero polynomial in the
vector and map parameters. The product of these finitely many
polynomials is nonzero, and $K$ is infinite. A common choice preserves
every product of bases, hence gives \eqref{eq:legal}. The diagonal
rank is at most $p(X)$, proving the claim. Rank zero is immediate.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:local}]
Repeat a letter $a$ throughout a word. Group the $t$ vectors for each
label in a mixed witness and divide the resulting subspace rank by
$t$. This gives a member of $B_{\rm mix}$, since domination forces
rank $t$ at each nonloop label. A separated witness gives an average
in $B_{\sep}$. Hence $b_j(t)\ge t\delta_j(B)$.

For each of the finitely many letters choose a minimizing table.
Lemma~\ref{lem:expand} gives a block achieving per-copy error at most
$\delta_j(B)+\eps$ on repetitions of the letter. In the separated
case use rational approximations to the convex weights. By repetition
take a common block length $k$ for all letters. Permute an arbitrary
word to collect equal letters, fill complete blocks as above, and use
any witnesses on the remaining positions. Undo the permutation. Thus
\begin{equation}\label{eq:left}
 t\delta_j(B)\le b_j(t)\le t(\delta_j(B)+\eps)+n(k-1)|A|.
\end{equation}
This proves the limit. For $j=2^n$ one letter lists every subset.
If a convex combination of dominators is $f$, each table of positive
weight equals $f$. These observations prove the last claims.
\end{proof}

In particular, if $kf$ is a subspace rank then $b_j(t)\le n(k-1)|A|$
in the mixed class, uniformly in $t$ at each fixed order. Also,
$S_D$ is empty below $d_j$ and cofinite above it. At $D=d_j$ a length
is feasible exactly when $b_j(t)=td_j$. If any length is feasible,
the feasible lengths form an additive semigroup containing all large
multiples of its greatest common divisor. Indeed the attained residues
modulo one feasible length form a subgroup, and one can add that
length to any representative. Section~\ref{sec:pap} will exhibit
both an empty endpoint and a periodic one.

\section{Relative entropy, information and prices}\label{sec:entropy}

Fix a column law $P$. Denote the infimum in \eqref{eq:prob} by
$r_P(D)$. The order of optimization matters here. We first fix $P$,
then allow an auxiliary input law to vary, and only at the end
maximize over $P$. This also handles budgets at which only some
lengths are feasible.

\subsection{A formula that includes feasible endpoints}

Write $\KL$ for relative entropy in nats. For $k\ge1$ put
$B_k=\supp P^k$ and let $\Gamma_k(P,D)$ be the joint laws $\pi$ on
$B_k\times\cH_k$ satisfying $\E_\pi L_H(X)\le kD\one$. Define
\begin{equation}\label{eq:joint}
 C_k(P,D)=\frac1k\min_{\pi\in\Gamma_k(P,D)}
               \KL(\pi\Vert P^k\otimes\pi_H),
 \qquad \min\varnothing=+\infty .
\end{equation}
The objective before division by $k$ is
\[
 G_k(\pi)=I_\pi(X;H)+\KL(\pi_X\Vert P^k)
         =-\mathsf H_\pi(X\mid H)-\sum_{x\in B_k}\pi_X(x)\log P^k(x).
\]
It is continuous and convex on the indicated finite simplex, including
laws with zero output probabilities. No equality $\pi_X=P^k$ is imposed.

\begin{lemma}[Conditional types at the budget]\label{lem:kl}
For each $P$ and $D\ge0$,
\begin{equation}\label{eq:kl}
                 r_P(D)=\inf_{k\ge1} C_k(P,D).
\end{equation}
\end{lemma}
\begin{proof}
For a fixed witness with positive success probability, condition
$P^k$ on its successful inputs and take the output to be that
witness. The cost constraint holds and $G_k$ is minus the log
success probability. Thus the right side is at most the left.

Conversely, fix a feasible $k$ in \eqref{eq:joint}.
Rational joint laws are dense in $\Gamma_k(P,D)$. For rational
$D$ this is a rational polytope, even when no point satisfies all
inequalities strictly. For irrational $D$, the minimum of
$\max_\ell\E_\pi L_H(X)_\ell/k$ over all laws on $B_k\times\cH_k$
is rational, by linear programming with integral costs. It is then
strictly below $D$. Mix in an arbitrarily small amount of such a
strictly feasible law before rational approximation. The argument
does not require $P$ itself to be rational.

Take a rational feasible $\pi$ and let $u$ run through multiples of
its denominator. Fix a sequence of $u$ output blocks with counts
$u\pi_H(h)$. Within the positions assigned to $h$, prescribe exactly
$u\pi(x,h)$ occurrences of each input block $x$. All words with
these counts succeed for the concatenated witness, including when
a row uses its budget exactly. Applying the multinomial type bound
\cite{cs} separately for each output gives probability at least
\[
  (u+1)^{-|B_k||\cH_k|}
    \exp\left\{-u\sum_{h:\,\pi_H(h)>0}\pi_H(h)
                  \KL(\pi_{X\mid h}\Vert P^k)\right\}
  =(u+1)^{-|B_k||\cH_k|}e^{-uG_k(\pi)}
\]
under $P^{ku}$. Keep $k,\pi$ fixed and send $u$ to infinity.
This gives $r_P(D)\le G_k(\pi)/k$. Density and continuity finish
the proof.
\end{proof}

\begin{corollary}[Mutual information]\label{cor:mi}
For $X\sim P^k$ let $J_k(P,D)$ be the minimum of $I(X;H)$ over
channels to $\cH_k$ with $\E L_H(X)\le kD\one$, with value infinity
if none exists. At every $D$ with $S_D\ne\varnothing$,
\begin{equation}\label{eq:info}
                  R_j(D)=\max_{P\in\cP(A)}\inf_{k\ge1}J_k(P,D)/k .
\end{equation}
\end{corollary}
\begin{proof}
Fixing $\pi_X=P^k$ gives $J_k(P,D)/k\ge C_k(P,D)$. At every
$t\in S_D$ an encoder choosing a covering witness gives
$J_t(P,D)\le\log U_t(D)$. Thus
$r_P(D)\le\inf_k J_k(P,D)/k\le R_j(D)$.
Choose the maximizing law in \eqref{eq:prob}. The argument only
identifies the two extrema after maximization over input laws.
\end{proof}

\subsection{Exponential moments and the role of strict feasibility}

\begin{proposition}\label{prop:prices}
For $D>d_j$ and every $P$,
\begin{equation}\label{eq:dual}
 r_P(D)=\max_{\theta\ge0}
 \left\{\inf_{k\ge1,\ h\in\cH_k}
  -k^{-1}\log\E_{P^k}e^{-\langle\theta,L_h\rangle}
                         -D\|\theta\|_1\right\}.
\end{equation}
\end{proposition}
\begin{proof}
Let $C$ be the closure of the union of the following translated
nonnegative orthants in $\R^{j+1}$, over all $k$ and all joint laws
on $B_k\times\cH_k$ without cost constraints,
\[
       \left(k^{-1}\E_\pi L_H,\ k^{-1}G_k(\pi)\right)+\R_+^{j+1}.
\]
Concatenating independent blocks adds the costs and divergences.
Indeed a concatenated table determines the tables on its separate
blocks by restriction. Repetitions give a dense set of length
proportions, so $C$ is convex. It contains a point strictly below
$D$ in every cost coordinate. Take a large $k$ with $b_j(k)<kD$
and put all mass on a supported word and a witness for that word.

By Lemma~\ref{lem:kl}, $r_P(D)$ is the smallest $c$ such that
$(D\one,c)\in C$. To check the effect of closure, mix any such point
with the strictly feasible one by a small positive proportion. Then
approximate by points of the union. All costs stay below $D$, and
the last coordinate can be made arbitrarily close to $c$.

A supporting normal at $(D\one,r_P(D))$ pointing into the half-space
containing $C$ has nonnegative entries by upward closure. Its last
entry is positive by strict feasibility. Normalize it to one and
call the remaining entries $\theta$. Minimizing in this direction
gives
\[
 r_P(D)=\inf_{k,\pi}
 \frac{G_k(\pi)+\E_\pi\langle\theta,L_H\rangle}{k}
                         -D\|\theta\|_1 .
\]
Other nonnegative prices give lower bounds. For a fixed output $h$,
minimizing over its conditional input law gives
$-\log\E_{P^k}e^{-\langle\theta,L_h\rangle}$ by nonnegativity of
divergence from the corresponding tilted law. The objective is an
average over outputs, so one minimizing output suffices at that
price. This proves \eqref{eq:dual}.
\end{proof}

For each $k$ choose a most probable word and a witness with excess
at most $b_j(k)$ on all its rows. Its term before subtracting the
budget in \eqref{eq:dual} is at most
$\log|A|+(b_j(k)/k)\|\theta\|_1$. Taking the limit bounds the
objective by $\log|A|-(D-d_j)\|\theta\|_1$. Zero price gives zero.
This proves the price bound and, by \eqref{eq:prob},
formula \eqref{eq:pressure}. As a supremum of affine functions of
$D$, $R_j$ is convex and nonincreasing on $D>d_j$. On
$D\ge d_j+\eta$ it is Lipschitz with constant $\log|A|/\eta$
for every $\eta>0$.

\begin{corollary}[Separated witnesses]\label{cor:sep}
In the separated class $r_P(D)=C_1(P,D)$ for $D\ge0$.
At every budget with $S_D\ne\varnothing$,
\[
 R_j^{\sep}(D)=\max_P\sup_{\theta\ge0}
 \left\{\min_{g\in\cH_1}
 -\log\E_P e^{-\langle\theta,L_g\rangle}-D\|\theta\|_1\right\}.
\]
The supremum need not be attained at the feasibility threshold.
\end{corollary}
\begin{proof}
Write $H=(H_1,\ldots,H_k)$ in this class. For a joint law $\pi$
let $\bar\pi=k^{-1}\sum_i\pi_{X_i,H_i}$. The conditional entropy
bound $\mathsf H_\pi(X\mid H)\le\sum_i\mathsf H_\pi(X_i\mid H_i)$ and convexity give
$G_k(\pi)\ge\sum_i G_1(\pi_{X_i,H_i})\ge kG_1(\bar\pi)$.
The average law meets the one-copy constraints. Products give the
reverse bound, hence $C_k=C_1$. At $D>d_j^{\sep}$ the moments
factor and \eqref{eq:dual} reduces to one copy. At $D=d_j^{\sep}$
the value $C_1(P,D)$ is right-continuous by compactness and
continuity of $G_1$. Pass down to this budget for fixed $P$.
The increasing limit of the suprema is the supremum of the
pointwise limits, since both operations are suprema. Apply
\eqref{eq:prob} when feasible. The one-row example in
Section~\ref{sec:pap} at zero budget requires unbounded prices.
\end{proof}

\section{When the exponential rate vanishes}\label{sec:mean}

A point mass at a hardest letter in Theorem~\ref{thm:local} shows
$d_j\le\tau_j$. The decisive difference between the games is that
\eqref{eq:tau} allows random letters. To relate this game to one-copy
strategies, write
\[
       a_h(\mu)=k^{-1}\E_{\mu^k}\big[h(U)-F_k(U)\big],
       \qquad h\in\cH_k,\quad\mu\in\cP(2^E),
\]
where $U$ has independently sampled sections. With $\Delta_j$ the
simplex on $[j]$, one has
\begin{equation}\label{eq:lambda}
 \tau_j=\max_{\lambda\in\Delta_j,\ \mu_1,\ldots,\mu_j\in\cP(2^E)}
          \inf_{k,h}\sum_{\ell=1}^j\lambda_\ell a_h(\mu_\ell).
\end{equation}
Indeed only the row marginals $\mu_\ell$ enter the expectations, and
every tuple occurs. For fixed marginals, the closure of the vectors
$(a_h(\mu_\ell))_{\ell=1}^j$ over all $k,h$ is compact and convex
by concatenation. Minimax against $\Delta_j$ proves \eqref{eq:lambda}.

In the separated class the weighted average is minimized by repeating
an optimal one-copy table against $\sum_\ell\lambda_\ell\mu_\ell$.
Thus for every $j$,
\begin{equation}\label{eq:sep}
 \tau_j\le\tau_j^{\sep}=
 D_{\sep}:=\min_{\sigma\in\cP(\cH_1)}
       \max_{X\subseteq E}\E_{g\sim\sigma}[g(X)-f(X)] .
\end{equation}
The equality uses finite minimax. In the mixed class,
$\sum_\ell\lambda_\ell\mu_\ell^k$ need not be a product law. This can change
the inner infimum even for fixed weights. An explicit calculation
follows Corollary~\ref{cor:bin}.

\subsection{The two sides of the threshold}

Changing one letter changes each excess by at most $n$. In fact,
if a row changes from $X$ to $Y$ in one position, the increase in
the witness rank is at most $|Y\setminus X|$ and the decrease in
the target rank is at most $|X\setminus Y|$. Reverse the change for
the opposite bound.

\begin{proposition}\label{prop:bound}
At every $D<\tau_j$ and every length,
\[
             U_t^*(D)\ge\exp\{2t(\tau_j-D)^2/n^2\}.
\]
If $D>d_j$ and $D\ge\tau_j$ then $R_j(D)=0$.
\end{proposition}
\begin{proof}
Take a maximizing $P$ in \eqref{eq:tau}. For each witness, some row
has mean at least $t\tau_j$. Its lower tail at $tD$ is at most
$\exp\{-2t(\tau_j-D)^2/n^2\}$ by bounded differences \cite{mc}.
The row may depend on the witness. Integrate a fractional cover
under $P^t$ to obtain the bound. Conversely, Jensen's inequality gives
\[
  \inf_{k,h}-k^{-1}\log\E_{P^k}e^{-\langle\theta,L_h\rangle}
 \le \inf_{k,h} k^{-1}\langle\theta,\E_{P^k}L_h\rangle
 \le \|\theta\|_1\tau_j .
\]
Apply \eqref{eq:pressure}, where $\theta=0$ gives zero.
\end{proof}

\begin{proposition}\label{prop:bounded}
For fixed $D>\tau_j$ the integer width stays bounded for all
sufficiently large lengths.
\end{proposition}
\begin{proof}
Choose $\tau_j<D'<D$. For each $P$ there is a block $(k,h)$ with
all mean excesses below $kD'$ under $P^k$. The strict inequalities
hold on a neighborhood of $P$. Compactness gives a finite list of
blocks whose neighborhoods cover the simplex.

Repeat each such witness on $\lfloor t/k\rfloor$ blocks and append
an arbitrary witness on the remainder. For any input law $P$ and
a block suited to its neighborhood, each total mean under $P^t$ is
at most $tD'+O(1)$, uniformly since the list is finite. The same
bounded-difference estimate as in Proposition~\ref{prop:bound} gives
failure probability at most $j e^{-ct}$ for a fixed $c>0$ at large $t$.

Now take an arbitrary word and let $P$ be its empirical law. Under
$P^t$ its type has probability at least $(t+1)^{-|A|}$ \cite{cs}.
Conditional on the type, the word is uniform over its permutations.
Equivalently, permuting the positions of the chosen matrix uniformly
leaves this fixed word uncovered with probability at most
$j(t+1)^{|A|}e^{-ct}$. Use $m$ independent permutations for each
block on the finite list, where $mc>\log|A|$. The expected number
of missed words is at most $|A|^t(j(t+1)^{|A|}e^{-ct})^m<1$ for all
large $t$.
\end{proof}

Together with the trivial bound $U_t(D)\le |A|^t$ when feasible,
these results complete the proof of Theorem~\ref{thm:main}.

\Needspace{14\baselineskip}
\subsection{Polynomial costs at the one-copy mean}

The following bound quantifies the effect of a fixed number of rows.
Its exponent uses $j-1$ because a final row can be handled by an
extremal choice after matching the other costs.

\begin{proposition}\label{prop:poly}
Use either class and put $D=D_{\sep}$. If $d_j<D$, then
\begin{equation}\label{eq:power}
             U_t^*(D)=O(t^{(j-1)/2}),\qquad U_t(D)=O(t^{(j+1)/2}).
\end{equation}
If $d_j=D$ and $S_D\ne\varnothing$, both widths are at most
polynomial along $S_D$, possibly with a different exponent.
\end{proposition}
\begin{proof}
First assume $d_j<D$. Choose an optimal law $\sigma$ in
\eqref{eq:sep} with support $G$ of size $s$. Let $C=ns|A|$.
Fix a length $r_0$ with $b_j(r_0)\le r_0D-C$, possible by
Theorem~\ref{thm:local}. Sample independent one-copy witnesses with
law $\sigma$ on the first $t-r_0$ positions. For a fixed input
group this prefix by letter $a$, with counts $m_a$.
For each group choose integer counts $v_{ag}$ summing to $m_a$
by rounding $m_a\sigma_g$ with errors less than one. These counts
give each row cost at most $(t-r_0)D+C$.

For every sufficiently large group define
\[
   B_a=\{z\in\mathbb Z^G:\ \textstyle\sum_g z_g=0,\ 
                      |z_g|\le\sqrt{m_a}\},\qquad B=\prod_{a\in A}B_a,
\]
taking $B_a=\{0\}$ in the small groups. For any $z,z'\in B$, all
entries of $v+z-z'$ are nonnegative if the cutoff for large groups
is chosen in terms of $\min_{g\in G}\sigma_g$. Each such count table
has probability at least $c/|B|$ for a constant $c>0$. Indeed
$|B_a|\asymp m_a^{(s-1)/2}$ in a large group, by choosing the first
$s-1$ coordinates in a suitably smaller box. For frequencies $q$ of
the perturbed counts, $q_g=\sigma_g+O(m_a^{-1/2})$ and
$m_a\KL(q\Vert\sigma)\le m_a\sum_g(q_g-\sigma_g)^2/\sigma_g=O(1)$.
Stirling's bounds for the multinomial mass therefore give a lower
bound of order $m_a^{-(s-1)/2}$. Small groups have a uniform positive
lower bound and there are at most $|A|$ groups.

Write $T_\ell(z)=\sum_{a,g}z_{ag}(g(a_\ell)-f(a_\ell))$. Each
$T_\ell$ is integer-valued and $O(\sqrt t)$ on $B$. Some common
level set of $T_1,\ldots,T_{j-1}$ has size at least
$c'|B|t^{-(j-1)/2}$, taking all of $B$ for $j=1$. Choose $z'$ there
maximizing $T_j$. As $z$ runs through the level set, the distinct
tables $v+z-z'$ preserve the first $j-1$ costs and cannot increase
the last. Their total probability is at least $cc't^{-(j-1)/2}$.
Rescale the prefix law by its reciprocal and attach every member of
a fixed suffix cover at budget $r_0D-C$. The suffix absorbs the
rounding error. This proves the fractional estimate, and
\eqref{eq:round} gives the integer one.

Now suppose $d_j=D$. The finite linear program in \eqref{eq:sep}
has a rational optimum $\sigma$. Take $q$ a multiple of its common
denominator and of one feasible length, so $q\in S_D$. Pick a
feasible representative of each attained residue modulo $q$ and
let $L$ be their maximum. For $t\in S_D$, $t\ge L$, reserve $L$
positions, group the rest by letter, and reserve the remainder
modulo $q$ of each group as well. The number $u$ reserved belongs
to $[L,L+(q-1)|A|]$ and is congruent to $t$ modulo $q$. It is
feasible by adding copies of $q$ to its representative.

Enumerate all possible reserved position sets of these bounded
sizes with $u\in S_D$, a polynomial number. For each, attach a full
cover on those positions. On its complement use the product law
of $\sigma$. For every word whose remaining counts are multiples
of $q$, exact counts $m_a\sigma_g$ occur with probability at least
$(t+1)^{-s|A|}$ by the type bound and meet every budget. Scale the
law by the reciprocal of this bound and sum over reserved sets.
Each word is covered by at least one choice. Use \eqref{eq:round}
once more.
\end{proof}

\Needspace{13\baselineskip}
\section{The non-Pappus matroid}\label{sec:pap}

Write $N$ for the rank-three matroid on $[9]$ with rank
$\min(3,|X|)$ except on the eight triples
\begin{equation}\label{eq:lines}
 \cT=(123,456,157,247,168,348,269,359),
             \qquad J=789 .
\end{equation}
We use strings for subsets. The triples in $\cT$ have rank two and
will be called lines. Two distinct lines meet in at most one point.
In particular every pair extends to a basis and every four-set
contains a basis. The distinguished triple $J$ is a basis.

\begin{theorem}[Two thresholds and an exact curve]\label{thm:pap}
Over every infinite field and for every fixed $j\ge1$,
\[
 d_j(N)=0,\qquad
 \tau_j(N)=\tau_j^{\sep}(N)=1/8,\qquad
 d_j^{\sep}(N)=
 \begin{cases}0&j<8,\\ 1/8&j\ge8.\end{cases}
\]
For $j\ge8$, exact covering is impossible at every positive length.
At order eight,
\begin{equation}\label{eq:420}
 1\le b_8(t)\le\min\{420,\lceil t/8\rceil\},
 \qquad b_8^{\sep}(t)=\lceil t/8\rceil .
\end{equation}
For every fixed $j$, the mixed fractional and integer widths at $D=1/8$
are respectively $O(t^{(j-1)/2})$ and $O(t^{(j+1)/2})$. At order one the two classes have the same rate,
\begin{equation}\label{eq:curve}
 R_1(D)=R_1^{\sep}(D)=
 \begin{cases}
 D\log(8D)+(1-D)\log\big(8(1-D)/7\big),&0\le D<1/8,\\
 0,&D\ge1/8 ,
 \end{cases}
\end{equation}
with $0\log0=0$.
\end{theorem}

For example, at order eight and $D=1/16$ a mixed cover exists for
$t\ge6720$ by \eqref{eq:420}, although no separated cover exists
at any length. The estimate gives a sufficient length only.
At order eight and $D=1/8$ the feasible separated lengths are precisely the multiples
of eight. Thus the qualification concerning $S_D$ in
Theorem~\ref{thm:main} is necessary.

\Needspace{14\baselineskip}
\subsection{A comparison for nine individual vectors}

The following affine inequality is the main reason that small
feasibility error does not imply small covering rate. Label the lines
in \eqref{eq:lines} by $H_1,\ldots,H_8$ in the displayed order.
Use the following tree on these eight vertices, with one basis $B_e$
attached to each edge $e$. Repetitions are counted.
\begin{equation}\label{eq:tree}
\begin{array}{c|ccccccc}
 e &14&15&18&23&25&57&68\\ \hline
 B_e&124&126&235&156&156&126&345
\end{array}
\end{equation}
Here $14$ denotes the edge joining $H_1$ and $H_4$. Each basis
contains two elements of each endpoint.

\begin{lemma}[A seven-edge comparison]\label{lem:tree}
For the rank $q$ of any nine vectors over a commutative field,
\begin{equation}\label{eq:affine}
              \sum_{H\in\cT}q(H)\ \ge\ q(J)+\sum_e q(B_e)-7 .
\end{equation}
No simplicity, domination or total rank assumption is required.
For $N$ the two sides are $16$ and $17$.
\end{lemma}
\begin{proof}
Root the tree at any $H_*$, assigning each other vertex $H$ its
incoming edge $e$. Write $T_e=H\cap B_e$. The slack
\[
 s_e=q(H)+1-q(B_e)
     =\big(q(H)-q(T_e)\big)+\big(1+q(T_e)-q(B_e)\big)
\]
is a sum of two nonnegative integers. We need
$q(H_*)+\sum_e s_e\ge q(J)$. This is immediate if one can root at a
line of rank three.

Hence assume all line ranks are at most two and root at $123$.
In the edge order of \eqref{eq:tree}, the pairs $T_e$ are
\[
                 24,\quad16,\quad35,\quad15,\quad56,\quad26,\quad34 .
\]
The second summands of the slacks contribute at least $2-q(123)$.
Indeed, if $q(123)=1$, either vector 2 is nonzero and spans vector
1, or vector 2 is zero. Accordingly adjoining 1 to $24$ or 2 to
$35$ has zero gain. At rank zero both gains vanish.
Thus any violation forces $q(J)=3$ and every first summand to vanish.

Write the first six vectors as $X_1,X_2,X_3,Y_1,Y_2,Y_3$ and
the last three as $Z_{12},Z_{13},Z_{23}$. The six cross-line
equalities from the pairs above force
\begin{equation}\label{eq:cross}
 Z_{ij}\in\langle X_i,Y_j\rangle\cap\langle X_j,Y_i\rangle
                      \quad(i<j).
\end{equation}
Let $U=\langle X_1,X_2,X_3\rangle$ and $V=\langle Y_1,Y_2,Y_3\rangle$.
Both have dimension at most two. We show that the three $Z$'s cannot
be independent, including in degenerate configurations.

Use $Z_{ji}=Z_{ij}$. If $X_i\in V$, both $Z_{ij}$ and $Z_{ik}$ lie
in $V$ for the other indices $j,k$. Independence would imply
$Z_{jk}\notin V$, so both $X_j,X_k$ are outside $V$. But then
\eqref{eq:cross} puts both $Z_{ij},Z_{ik}$ in $\langle Y_i\rangle$.
Thus every $X_i$ is outside $V$, and symmetrically every $Y_i$ is
outside $U$.

If $U\cap V=0$, no $Z_{ij}$ can belong to $U$. Otherwise
\eqref{eq:cross} puts this nonzero vector in both $\langle X_i\rangle$
and $\langle X_j\rangle$. Then $Z_{ij},Z_{ik},Z_{jk}$ all lie in
$\langle X_i,Y_k\rangle$, contradicting independence. The same
argument excludes $Z_{ij}\in V$. Hence both components of every
$Z_{ij}$ in $U\oplus V$ are nonzero. Comparing the components in
\eqref{eq:cross} forces $X_i,X_j$ to be proportional and likewise
$Y_i,Y_j$ for every pair. This would give
$\dim(U+V)\le2$. Hence the two spaces meet, and independence requires
that both be planes with a common one-dimensional intersection.

Choose coordinates with that intersection on the third axis.
After rescaling,
$X_i=(1,0,a_i)$ and $Y_i=(0,1,b_i)$. For distinct parameter pairs
$(a_i,b_i),(a_j,b_j)$, the intersection in \eqref{eq:cross} is
spanned by
\[
             (b_i-b_j,\ a_i-a_j,\ a_i b_i-a_j b_j).
\]
If two pairs coincide, the two intersections with the remaining
pair coincide as well, unless all pairs agree, which contradicts
$\dim U=2$. If all pairs are distinct, the three displayed difference
vectors are dependent. This proves \eqref{eq:affine}.
\end{proof}

In particular $N$ has no scalar representation. Lemma~\ref{lem:tree}
also applies after arbitrary contractions on other copies. The next
construction will show why the inequality cannot hold for all
normalized subspace ranks.

\Needspace{14\baselineskip}
\subsection{Representations and the feasibility budget}

\begin{lemma}\label{lem:models}
Over every infinite field each single relaxation of $N$ is
representable, and $2f_N$ is a subspace rank, where $f_N$ denotes
the rank of $N$. A single relaxation increases the rank of exactly
one of the eight lines by one.
\end{lemma}
\begin{proof}
Take indeterminates $a,b,c$. Consider
\[
 \begin{pmatrix}
 1&0&1&0&1&1&0&b&1-u\\
 0&1&1&0&b&b&v&b&1-u+(b-1)(a-u)\\
 0&0&u&1&1&a&1&a&a(1-u)
 \end{pmatrix}.
\]
For clarity, the complete counts of three-column minors are
\begin{center}
\begin{tabular}{@{}clc@{}}
\toprule
$(u,v)$&Triples with zero polynomial&Primitive minors\\
\midrule
$(0,b)$&$\cT\cup\{J\}$&75\\
$(c,b)$&$\cT\setminus\{123\}$&77\\
$(0,c)$&$\cT\setminus\{157\}$&77\\
\bottomrule
\end{tabular}
\end{center}
Here is a determinant check valid in every characteristic. At
$(u,v)=(0,b)$ the product of the 75 minors outside
$\cT\cup\{J\}$, in increasing column order, is
\[
 [ab(a-1)(b-1)]^{24}(b-a)(ab-a+1)(ab-b+1).
\]
This follows by the three-term determinant expansion and collecting
factors. The two other rows specialize to the first at $c=0$ and
$c=b$, respectively. The two additional minors, at the relaxed
line and at $J$, are respectively
\[
 (c,\ bc(a-1)(b-1)),\qquad (b-c,\ a(b-1)(b-c)).
\]
The remaining seven line minors vanish in each case by substitution.
The displayed products are nonzero over every prime field, so all
required minors can be kept nonzero over $K$. The script independently
checks the gcd of the integer coefficients for every minor.
The permutations
$(1\,2\,3)(4\,5\,6)(7\,9\,8)$ and $(1\,4)(2\,5)(3\,6)$ preserve
the lines and act transitively within the two baseline lines and
within the six cross lines. Thus the last two rows supply all
eight relaxations.

For the subspace representation let $A,B$ now denote generic
$2\times2$ matrices, and take the nine block columns $C_i$ of
\[
 \begin{pmatrix}
 I&0&I&0&I&I&0&B&I\\
 0&I&I&0&B&B&B&B&I+(B-I)A\\
 0&0&0&I&I&A&I&A&A
 \end{pmatrix}.
\]
Each line spans at most four dimensions, as seen from
\begin{align*}
 C_3&=C_1+C_2, & C_6&=C_5+C_4(A-I),\\
 C_7&=C_5-C_1=C_2B+C_4, &
 C_8&=C_6+C_1(B-I)=C_3B+C_4A,
\end{align*}
and $C_9=C_6+C_2(I-B)(I-A)=C_3(I-A)+C_5A$.
For every basis other than $J$, specializing $A=aI,\ B=bI$ gives
a nonzero determinant polynomial by the first row of the minor table.
For $J$, elimination in $C_7x+C_8y+C_9z=0$ gives
$z=-By$, $x=-Ay+ABy$ and $(AB-BA)y=0$.
The commutator is invertible at $A=E_{12},B=E_{21}$, the matrix
units, even in characteristic two. The product of all basis
determinants is therefore nonzero. A common specialization preserves
all bases. Pairs extend to bases and four-sets contain bases, giving
the desired ranks on every subset.
\end{proof}

\begin{proof}[Proof of the feasibility claims in Theorem~\ref{thm:pap}]
By Lemmas~\ref{lem:expand} and \ref{lem:models}, $d_j=0$ for every
fixed $j$. Exact interpolation of all eight lines supported on one
copy is impossible. Indeed, contract a product of target bases on
the other copies. The resulting scalar rank dominates $f_N$, has
rank three, and cannot increase any of those eight ranks. Exactness
would therefore contradict Lemma~\ref{lem:tree}.

One separated table misses at least one line per copy on the repeated
eight-line input. Thus $b_8^{\sep}(t)\ge\lceil t/8\rceil$. Conversely,
if a column omits a line, relax that line at zero cost on the column.
Otherwise the column lists all lines once, and we can choose any
one row for a unit cost. Balance these choices across rows to get
equality. For $j<8$ a line is always absent. For $j\ge8$ the lower
bound $d_j^{\sep}\ge1/8$ persists, and the uniform mixture of the eight
relaxations gives the reverse bound by Theorem~\ref{thm:local}.

To obtain the constant in \eqref{eq:420}, consider the columns that
list all eight lines. Simultaneous permutations of the indices of
$X_i,Y_i$ in \eqref{eq:cross}, with the corresponding relabeling
of the $Z$'s, together with interchange of the two baselines, give
a group of order $12$. Its action on the lines is faithful. Indeed
the baseline swap is detected by $123$, and the cross lines record
the ordered pairs of unequal indices. Its action on the $8!$ lists
is therefore free, with $3360$ orbits. Pair columns within each orbit.
A relabeling makes the two columns identical, so the two-copy
expansion of $2f_N$ answers all their rows exactly. Undo the
relabeling. At most $3360$ columns remain unpaired. Balancing
their unit errors costs at most $420$ in any row.
\end{proof}

\subsection{What one mixed matrix can cover}

For a witness $h$ on $N\oplus M'$ let $Z$ be a subset of the other
summand, whose target rank is $f'$. Set
\[
       x_T=h(T\cup Z)-f_N(T)-f'(Z)\qquad(T\subseteq[9]).
\]
For any basis $B$ of $N$, the rank $h_B(Z)=h(B\cup Z)-3$ is a
witness on $M'$ by \eqref{eq:legal}. In particular $x_B$ is its
excess there, and the choice of $h_B$ is independent of $Z$.

\begin{lemma}[One-step comparison]\label{lem:elim}
For every nonincreasing convex function $\phi$ on $[0,\infty)$,
\[
           \sum_{H\in\cT}\phi(x_H)
              \le \phi(1+x_J)+\sum_e\phi(x_{B_e}).
\]
\end{lemma}
\begin{proof}
Apply \eqref{eq:affine} to the nine vectors modulo the span of $Z$,
of rank $q(T)=h(T\cup Z)-h(Z)$. The common offset cancels, giving
\[
                  \sum_H x_H\ge 1+x_J+\sum_e x_{B_e}.
\]
Root \eqref{eq:tree} at a line of largest excess $x_*$. For each
nonroot vertex $H$ its incoming basis has $q(B_e)\le q(H)+1$,
hence $x_{B_e}\le x_H$. If $1+x_J\le x_*$, monotonicity suffices.
Otherwise the sum of these seven decreases is at least
$1+x_J-x_*$. Each decrease starts at or below $x_*$. By convexity
the gain in $\phi$ per unit decrease is at least
$(\phi(x_*)-\phi(1+x_J))/(1+x_J-x_*)$. Adding the gains proves
the result. The multiset of bases on the right is the same for
every choice of the root.
\end{proof}

\begin{corollary}\label{cor:bin}
Choose a uniform line independently in each of $t$ copies. Let
$Z_h$ be the resulting one-row excess of a mixed witness. Then
\begin{equation}\label{eq:bin}
       \E\phi(Z_h)\le \E\phi(Y),\qquad Y\sim\Bin(t,1/8)
\end{equation}
for every nonincreasing convex $\phi$. A sum of single relaxations
attains equality.
\end{corollary}
\begin{proof}
Divide Lemma~\ref{lem:elim} by eight. The right side averages eight
fixed contractions, one of which adds a unit to the argument.
Conditional on any such contraction, the remaining tests still have
the product law. Induct on the length, using $\phi(\cdot+1)$ for
the shifted term. The recursion adds one independent Bernoulli
variable of mean $1/8$. For separated single relaxations, the
excess counts independent hits of the chosen lines.
\end{proof}

\paragraph{Why the row laws cannot always be averaged.}
In \eqref{eq:lambda} take $j=8$, uniform weights and one point
mass at each line. The inner infimum is zero because the two-copy
expansion is exact on every repeated line. Replacing all marginals
by their average gives the uniform line law in each row.
Corollary~\ref{cor:bin} with $\phi(z)=-z$ and the equality example
give inner value $1/8$. This comparison fixes the row laws before
minimizing. It does not assert a gap between the maximized values.

\begin{proof}[Completion of Theorem~\ref{thm:pap}]
Use $\phi(z)=-z$ in \eqref{eq:bin} and repeat the random row $j$
times. This forces mean excess at least $t/8$ for every witness.
The uniform single-relaxation strategy gives $D_{\sep}\le1/8$.
Equations \eqref{eq:tau} and \eqref{eq:sep} give equality of all
these thresholds. Proposition~\ref{prop:poly} gives the asserted
power bounds.

At order one the uniform input on lines and $\phi(z)=e^{-sz}$ give
\[
          \E e^{-sZ_h}\le ((7+e^{-s})/8)^t,\qquad s\ge0 .
\]
Conversely, for any input law on one copy a least likely line has
probability at most $1/8$. Relaxing it gives a one-copy moment at
least $(7+e^{-s})/8$. Formula \eqref{eq:pressure} therefore reduces,
for $D>0$ in either class, to
\[
               \max_{s\ge0}\{-\log((7+e^{-s})/8)-sD\}.
\]
For $0<D<1/8$ the maximizer has $e^{-s}=7D/(1-D)$, and for
$D\ge1/8$ take $s=0$. The zero-budget supremum in
Corollary~\ref{cor:sep} cannot be attained at finite $s$, since
$-\log((7+e^{-s})/8)<\log(8/7)$. At $D=0$, sending $s$ to infinity in the
moment bound gives success probability at most $(7/8)^t$.
Independently uniform single relaxations cover every word with
probability at least $(7/8)^t$. Thus both fractional widths equal
$(8/7)^t$ exactly, and \eqref{eq:round} gives the claimed rate.
\end{proof}

At order one and $D\ge1/8$, eight matrices suffice at every length.
Repeat each of the eight relaxations on all copies. A least frequent
line occurs at most $\lfloor t/8\rfloor$ times. Different rows may
have different least frequent lines, which is why this argument
does not supply the simultaneous result.

\Needspace{14\baselineskip}
\subsection{An exact finite formula for separated covers}\label{sec:count}

In this subsection display the order $j$ in the notation for widths.
For $1\le j\le8$ take
\[
 (C_1,\ldots,C_j,C_0)\sim
  \operatorname{Multinomial}\big(t;1/8,\ldots,1/8,1-j/8\big),
 \qquad a=\lfloor tD\rfloor .
\]
Here each of the first $j$ categories has probability $1/8$.
The last count $C_0$ records positions with no hit in the $j$ rows.

\begin{theorem}\label{thm:count}
For every $t\ge1$, $D\ge0$ and $1\le j\le8$,
\begin{equation}\label{eq:count}
 U_{t,j}^{*,\sep}(D)=\frac{1}{\Pr\{\max_{1\le\ell\le j} C_\ell\le a\}},
                    \qquad 1/0=+\infty.
\end{equation}
For $1\le j<8$ and $0\le D<1/8$ this gives
\begin{equation}\label{eq:sepcurve}
 R_j^{\sep}(D)=jD\log(8D)+(1-jD)\log\frac{1-jD}{1-j/8}.
\end{equation}
For fixed $0<D<1/8$ and $j<8$, more precisely,
\[
 U_{t,j}^{*,\sep}(D)=\Theta_{j,D}\big(t^{j/2}\exp(tR_j^{\sep}(D))\big).
\]
At the order-eight boundary $D=1/8$ and $t=8m$,
\begin{equation}\label{eq:factorial}
       U_{8m,8}^{*,\sep}(1/8)
         =\frac{8^{8m}(m!)^8}{(8m)!}=\Theta(m^{7/2}).
\end{equation}
\end{theorem}
\begin{proof}
Independently choose a uniform single relaxation in each position.
For a fixed input, expose all choices except one. If a row already
exceeds $a$, the conditional success probability is zero. Otherwise
let $I$ be the rows that have spent exactly $a$ units. The number of
bad choices at the remaining position equals the number of distinct
lines appearing there in the rows of $I$. This number is at most
$|I|$, with equality when the entire column lists $j$ distinct lines.
Replacing that column by distinct lines can only decrease success.
Repeat position by position. On the resulting word the losses have
the displayed multinomial law. Rescaling the product strategy gives
the upper bound whenever the probability is positive.

Conversely, sample at each position a uniformly ordered list of
$j$ distinct lines, independently across positions. In any fixed
separated witness, mark one line missed by each local table.
Its row of occurrence, or absence, has the stated probabilities.
The actual losses dominate these counts coordinatewise. Thus every
witness succeeds with probability at most the denominator in
\eqref{eq:count}. Integrating a fractional cover proves equality,
including infeasibility when the denominator vanishes.

For $j<8$ and $D=0$ the probability is $(1-j/8)^t$. Fix
$0<D<1/8$. Within the success box, decreasing a positive count
$c_\ell$ by one and increasing $c_0$ by one multiplies its mass by
\[
 \frac{(8-j)c_\ell}{t-\sum_i c_i+1}
 \le\frac{(8-j)D}{1-jD}<1,
\]
where the sum runs from $1$ to $j$. Summing geometric series from
the corner $(a,\ldots,a)$ bounds the probability by a constant
times its mass there. Stirling's formula at that corner gives
\eqref{eq:sepcurve} and the stated power of $t$, since rounding
$tD$ affects the mass by a bounded factor. Use \eqref{eq:round}
for the integer rate. For eight rows at $D=1/8$ and $t=8m$, all
counts must equal $m$, giving \eqref{eq:factorial}.
\end{proof}

In contrast, at $D=1/8$ the mixed fractional width at order eight
is $O(t^{7/2})$ for all large $t$ by \eqref{eq:power}. The lower
bound in \eqref{eq:factorial} uses separated witnesses. We do not
infer the same lower bound for mixed matrices or the same power
for the minimum integer list.

\Needspace{17\baselineskip}
\subsection{A uniform bound on the saving at order one}

At order one the convex comparison controls the entire finite-length
gap. We use the log-concave tail comparison of
\cite[Theorem~1.3 and Remark~1.4]{pin}, giving the short calculation
on the integer lattice for clarity.

\begin{corollary}\label{cor:tail}
Let $Y\sim\Bin(t,1/8)$, $a=\lfloor tD\rfloor$ and $p_a=\Pr(Y\le a)$.
For every $t\ge1$ and $D\ge0$,
\begin{equation}\label{eq:tail}
       \frac{1}{\mathrm e\,p_a}\le U_{t,1}^*(D)
            \le U_{t,1}^{*,\sep}(D)=\frac1{p_a}.
\end{equation}
For $D<1/8$ the numerator $1/\mathrm e$ can be replaced by
$\max\{1/\mathrm e,1-7a/(t-a+1)\}$. For each fixed $0<D<1/8$,
\[
            U_{t,1}^*(D)=\Theta_D\big(\sqrt t\, e^{tR_1(D)}\big).
\]
\end{corollary}
\begin{proof}
The upper bound follows from \eqref{eq:count}. For $a=0$ equality
of the two widths was proved above, and for $a\ge t$ both are one.
Suppose $1\le a<t$. Write $p_i=\Pr(Y\le i)$ and $w_i=\Pr(Y=i)$.
For $0\le i\le t$ the ratios $w_{i-1}/w_i=7i/(t-i+1)$ increase,
taking $w_{-1}=0$. Thus $p_{i-1}/p_i$ increases as well, as the
$w$-weighted average of these ratios from $0$ to $i$. It equals
one beyond $t$. Set $r=p_{a-1}/p_a$ and $s=-\log r>0$. Multiplying
successive ratios on either side of $a$ gives
$\Pr(Y\le x)\le p_a e^{s(x-a)}$ for all real $x$.
Apply \eqref{eq:bin} to the positive part of $1+s(a-z)$ to get
\[
 \Pr(Z_h\le a)\le\E(1+s(a-Y))_+
 =s\int_{-\infty}^{a+1/s}\Pr(Y\le x)\,dx\le \mathrm e\,p_a .
\]
The alternative function $(a+1-z)_+$ bounds the same probability by
$\sum_{i=0}^a p_i\le p_a/(1-r)$, where $r\le7a/(t-a+1)$.
Integrate a fractional cover. For fixed $0<D<1/8$ the mass $w_a$
and the tail $p_a$ are within a constant factor by the same ratio
bound. Stirling's formula applied to $w_a$ now gives the last claim,
since replacing $tD$ by its floor costs a bounded factor.
\end{proof}

For instance, at $D=1/16$ the separated fractional cost is at most
$15/8$ times the mixed cost, uniformly in the length. The estimate
concerns fractional covers. Passing to integer lists via
\eqref{eq:round} can introduce a length-dependent factor.

\section{Scope and reproducibility}

The distribution in Theorem~\ref{thm:product} is on a single column,
whereas the optimization over witnesses may still require long
blocks. The probability and mutual information formulas apply whenever
some length is feasible. For mixed witnesses we only assert the
price formula strictly above feasibility. At a boundary, closing
the set of cost vectors before imposing a budget can introduce
points that need not be approximable within that budget. The
constant $420$ is an upper bound. The optimal mixed list size at
the eight-row transition remains undetermined here.

The source contains a Python verification script. For a source file
named \texttt{paper.tex}, the following commands extract and run it
with Python 3.10 or later and the standard library.
\begin{verbatim}
sed -n "s/^%Q10 //p" paper.tex > verify.py
python3 verify.py
\end{verbatim}
It expands the integer minors in Lemma~\ref{lem:models}, checks the
tree and the group action, and verifies an explicit two-fold
example over $\mathbb F_3$. As an independent check of the degenerate
cases in Lemma~\ref{lem:tree}, it enumerates partitions of nine labels
and a zero sentinel. Of $115975$ partitions, $808$ survive a first
rank bound from the number of distinct nonzero points. Merging
lines sharing two distinct points leaves only the simple case.
The proof of Lemma~\ref{lem:tree} does not require this enumeration.
The script also checks the parity game, boundary frequencies,
count perturbations, the multinomial formula and the binomial
comparisons on finite instances.
These tests complement the proofs for general lengths.

\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

% References follow the declarations.


\begin{thebibliography}{99}
\bibitem{cs} I. Csisz\'ar,
The method of types,
\emph{IEEE Trans. Inform. Theory} \textbf{44} (1998), 2505--2523.
\href{https://doi.org/10.1109/18.720546}{DOI}.

\bibitem{df} P. Diaconis and D. Freedman,
Finite exchangeable sequences,
\emph{Ann. Probab.} \textbf{8} (1980), 745--764.
\href{https://doi.org/10.1214/aop/1176994663}{DOI}.

\bibitem{el} S. El Rouayheb, A. Sprintson and C. Georghiades,
A new construction method for networks from matroids,
\emph{Proc. IEEE Int. Symp. Inform. Theory} (2009), 2872--2876.
\href{https://eceweb1.rutgers.edu/~csi/docs/MatroidalNet.pdf}{Authors' manuscript}.

\bibitem{ky} L. K\"uhne and G. Yashfe,
On entropic and almost multilinear representability of matroids,
\href{https://arxiv.org/abs/2206.03465}{arXiv:2206.03465} (2022).

\bibitem{li} Y. Li,
Foundations of quantitative transfer theory: Obstruction depth,
covering width, and sharp rank interpolation,
\href{https://hexagonmath.org/2612.09352v1}{Hexagon preprint 2612.09352v1} (2026).

\bibitem{lovasz} L. Lov\'asz,
On the ratio of optimal integral and fractional covers,
\emph{Discrete Math.} \textbf{13} (1975), 383--390.
\href{https://doi.org/10.1016/0012-365X(75)90058-8}{DOI}.

\bibitem{mc} C. McDiarmid,
On the method of bounded differences, in \emph{Surveys in Combinatorics, 1989},
London Math. Soc. Lecture Note Ser. \textbf{141}, Cambridge University Press,
1989, 148--188. \href{https://doi.org/10.1017/CBO9781107359949.008}{DOI}.

\bibitem{pz} R. A. Pendavingh and S. H. M. van Zwam,
Skew partial fields, multilinear representations of matroids, and a matrix tree theorem,
\emph{Adv. Appl. Math.} \textbf{50} (2013), 201--227.
\href{https://doi.org/10.1016/j.aam.2011.08.003}{DOI}.

\bibitem{rado} R. Rado,
A theorem on independence relations,
\emph{Quart. J. Math. Oxford Ser.} \textbf{13} (1942), 83--89.
\href{https://doi.org/10.1093/qmath/os-13.1.83}{DOI}.

\bibitem{lw} C. Lancien and A. Winter,
Flexible constrained de Finetti reductions and applications,
\emph{J. Math. Phys.} \textbf{58} (2017), no.~9.
\href{https://doi.org/10.1063/1.5003633}{DOI}.

\bibitem{pin} I. Pinelis,
Binomial upper bounds on generalized moments and tail probabilities of
(super)martingales with differences bounded from above,
\emph{IMS Lecture Notes Monogr. Ser.} \textbf{51} (2006), 33--52.
\href{https://doi.org/10.1214/074921706000000743}{DOI}.

\bibitem{su} E. R. Scheinerman and D. H. Ullman,
\emph{Fractional Graph Theory: A Rational Approach to the Theory of Graphs},
Wiley, 1997. \href{https://www.ams.jhu.edu/ers/wp-content/uploads/2015/12/fgt.pdf}{Authors' electronic edition} (2008).
\end{thebibliography}
\end{document}